\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black,
  pdftitle={Merge Trees and Optimal Bin Packings},
  pdfauthor={Wong Sui Long},
  pdfkeywords={bin packing, merge trees, optimal partitions, Huffman trees, combinatorial optimization},
  pdfsubject={Bin packing, nested partitions and two-capacity certificates}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem*{example*}{Example}
\newcommand{\exc}{\mathcal E}
\newcommand{\load}{\ell}
\newenvironment{conditions}{%
  \begin{enumerate}

  \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}
}{\end{enumerate}}
\begin{document}
\begin{center}
  {\LARGE\bfseries Merge Trees and Optimal Bin Packings\par}
  \medskip
  \renewcommand{\thefootnote}{\ensuremath{\ast}}
  {\large Wong Sui Long\footnote{The author is supported by the NUS Singaporean/PR Graduate Fellowship.}\par}
  \smallskip
  {\small Department of Mathematics, National University of Singapore, Singapore 119076\par
  \href{mailto:Wongsuilong@u.nus.edu}{Wongsuilong@u.nus.edu}\par}
\end{center}
\setcounter{footnote}{0}

\begin{abstract}
As bin capacity increases, can we maintain an optimal packing by
merging bins without ever splitting them? We study this question for
items of positive integer weights, allowing oversized items to occupy
bins by themselves. Let \(W\) and \(L\) denote the total and largest
item weights, respectively, and let \(\beta_k^{\mathrm{o}}\) be the
least capacity \(C\ge L\) at which \(k\) bins suffice. We prove that
a merge tree optimal at every \(C\ge L\) exists if and only if
\(\beta_2^{\mathrm{o}}+\beta_3^{\mathrm{o}}\ge W\), and classify all
multisets satisfying this inequality. More generally, we determine the
least \(K\) for which a merge tree optimal at every \(C\ge K\) exists.
For any \(K\ge0\), such a tree exists if and only if each pair
\(K\le C<D<2C\) admits a merge tree optimal at both capacities.
\end{abstract}

\begingroup\small
\par
\endgroup

\section{Introduction}

In the classical bin packing problem, we seek to pack a given collection of
weighted items into as few bins of a prescribed capacity as possible~\cite{delorme}.
As the capacity increases, fewer bins may suffice. Given two capacities
\(C<D\), can we obtain an optimal packing at \(D\) by merging bins of
some optimal packing at \(C\)?

More generally, we ask for which multisets of weights we can choose an
optimal packing at every capacity so that increasing the capacity
requires only merging bins. When this is impossible, we seek the least
capacity from which such a choice can be made.

We allow an item exceeding the capacity to occupy a bin by itself.
Thus, at capacity zero, every item stands alone. Starting from this
packing, we record successive merges in a \emph{merge tree}, whose
leaves represent the items and whose internal nodes represent merges
of two bins. At capacity \(C\), we perform all merges that produce
bins of weight at most \(C\). A merge tree is optimal at \(C\) if
the resulting packing uses the fewest possible bins.

In the minimax version of multi-way number
partitioning~\cite[Section~4.1]{schreiber}, we fix the number
of bins and minimize the maximum load. Can a
single sequence of merges attain this minimum for every bin count?
We show that this is possible exactly when a single merge tree is
optimal at every capacity that accommodates the heaviest item
(Corollary~\ref{cor:partition-chain}).

Lin et al.~\cite{lin} study how closely a nested sequence of
solutions can approximate the optimum at each cardinality.
In hierarchical clustering the solutions are partitions ordered by
refinement. On finite ultrametric spaces, Draganov et
al.~\cite[Theorem~4.2]{draganov} show that a single hierarchy can
attain the \(k\)-center optimum for every \(k\). For maximum load,
even four items can preclude such a hierarchy
(Example~\ref{ex:obstruction}).

To describe a merge tree formally, we identify each node with the
set of items in the corresponding bin.

\begin{definition}
Let \(I=\{1,\ldots,n\}\) be a nonempty set of items with positive
integer weights \(w_1\le\cdots\le w_n\). For \(A\subseteq I\) put
\(w(A)=\sum_{i\in A}w_i\).
A \emph{full binary merge tree}, or simply a \emph{merge tree}, on \(I\)
is a collection \(H\) of nonempty subsets of \(I\) with the following
properties.
\begin{enumerate}
\setlength{\itemsep}{0pt}
\setlength{\parsep}{0pt}
\item \(I\in H\) and \(\{i\}\in H\) for every \(i\in I\).
\item \(A\cap B\in\{\varnothing,A,B\}\) for all \(A,B\in H\).
\item For every nonsingleton \(A\in H\), there exist
\(A_1,A_2\in H\) such that \(A=A_1\sqcup A_2\).
\end{enumerate}
We call the members of \(H\) \emph{clades}, the singletons \emph{leaves}
and the nonsingletons \emph{joins}. By property~2, the sets \(A_1,A_2\)
in property~3 are precisely the maximal proper subsets of \(A\) in \(H\).
We call them the \emph{children} of \(A\). Every clade except the
\emph{root} \(I\) has a unique \emph{parent}, the smallest clade
strictly containing it.
\end{definition}
In the terminology of Bryant and Steel~\cite[p.~1148]{bryant-steel},
\(H\) is a \emph{maximum hierarchy} on \(I\).
If there are \(j\) joins, counting edges by their parent and then by
their child gives \(2j=n+j-1\), so \(j=n-1\).
The \emph{cost} of a merge tree is its weighted external path length
\(\sum_{i=1}^n w_i d_i\), where \(d_i\) is the depth of leaf \(i\)
and the root has depth zero.

Throughout, write \(s=w_1\), \(L=w_n\) and \(W=w(I)\) for the smallest,
largest and total weights, respectively. We also set \(I'=I\setminus\{n\}\)
and \(U=w(I')=W-L\).

\begin{definition}\label{def:univ}
A \emph{capacity} \(C\) is a nonnegative integer.
The \emph{bins allowed at capacity \(C\)} form the family
\[
  \mathcal A_C=\{A\subseteq I:\lvert A\rvert=1\text{ or }0<w(A)\le C\}.
\]
A \emph{packing at capacity \(C\)} is a partition \(P\) of \(I\)
with \(P\subseteq\mathcal A_C\). We call \(C\) \emph{ordinary} if
\(C\ge L\), in which case no packing contains an oversized singleton.
Since the singleton partition is a packing at every capacity, the minimum
\(B_C=\min\{\lvert P\rvert:P\text{ is a packing at capacity }C\}\)
is well defined.
A packing \(P\) at capacity \(C\) is \emph{optimal} if \(|P|=B_C\).

The \emph{cut} \(H_C\) of a merge tree \(H\) at \(C\) consists of
the inclusion-maximal members of \(H\cap\mathcal A_C\).
The tree is \emph{optimal at \(C\)}
if \(\lvert H_C\rvert=B_C\), and \emph{universally
optimal} if this holds at every capacity.
A multiset of weights is \emph{admissible} if there exists a universally
optimal merge tree and \emph{ordinarily admissible} if there exists a
merge tree optimal at every ordinary capacity. Two capacities are
\emph{incompatible} if no merge tree is optimal at both.
\end{definition}

Since every singleton is allowed, each item belongs to a maximal allowed
clade, which is unique by property~2. Thus \(H_C\) is a packing at
capacity \(C\), so \(B_C\le |H_C|\). For \(C\ge W\), we have \(H_C=\{I\}\).
For \(C\geq L\), \(H_C\) is the partition into maximal clusters
of weight at most \(C\) used by Kapralov et al.~\cite[Definition~13]{kapralov}.
For \(C<L\), they take the singleton partition, whereas \(H_C\) may
still contain nonsingleton bins.

The following example shows that our opening question has a negative
answer even for four~items.

\medskip
\noindent\begin{minipage}{\linewidth}
\begin{example}\label{ex:obstruction}
Take \((w_1,w_2,w_3,w_4)=(2,2,3,3)\). Every optimal packing at
capacity \(4\) places the two items of weight \(2\) together, whereas
every optimal packing at capacity \(5\) separates them. Since merging
bins cannot separate items, capacities \(4\) and \(5\) are incompatible.
Both capacities are ordinary, so this multiset is not even ordinarily
admissible. In each tree below, the highlighted nodes form the cut at
the indicated capacity.
\end{example}
{\centering
\includegraphics[width=0.86\linewidth,trim=0 8 0 0,clip]{capacity-example.pdf}\par}
\end{minipage}\par\bigskip

For \(k\ge1\), let \(\beta_k\) and \(\beta_k^{\mathrm{o}}\) be the
least capacity and the least ordinary capacity, respectively, at
which \(k\) bins suffice. Thus
\[
     \beta_k=\min\{C:B_C\le k\},\qquad
     \beta_k^{\mathrm{o}}=\max\{L,\beta_k\}.
\]
Since singletons are allowed, \(\beta_k=0\) for \(k\ge n\).
For a nonempty \(J\subseteq I\), we use \(B_C(J)\), \(\beta_k(J)\)
and \(\beta_k^{\mathrm{o}}(J)\) for the corresponding quantities on \(J\).

The \emph{load} of a bin \(A\) is \(w(A)\).
For a partition \(P\) of \(I\), write \(\load(P)=\max_{A\in P}w(A)\)
for its maximum load. For \(C\ge L\), \(P\) is a packing at capacity
\(C\) if and only if \(\load(P)\le C\). Thus, for \(1\le k\le n\),
\[
    \beta_k^{\mathrm{o}}=\min_{|P|\le k}\load(P)=\min_{|P|=k}\load(P),
\]
where the second equality follows since splitting bins cannot increase
the maximum load. We call \(P\) an \emph{optimal \(k\)-bin partition}
if \(|P|=k\) and \(\load(P)=\beta_k^{\mathrm{o}}\).

In Example~\ref{ex:obstruction}, the incompatible capacities are precisely
\(\beta_3^{\mathrm{o}}=4\) and \(\beta_2^{\mathrm{o}}=5\). Our first
result shows that these two capacities suffice to determine ordinary
admissibility in general.

\begin{theorem}[Ordinary admissibility]\label{thm:ordinary}
The following are equivalent.
\begin{conditions}
\item\label{part:ordinary-tree} There exists a merge tree optimal at every \(C\ge L\).
\item\label{part:ordinary-pair} There exists a merge tree optimal at both
\(\beta_3^{\mathrm{o}}\) and \(\beta_2^{\mathrm{o}}\).
\item\label{part:ordinary-sum} \(\beta_2^{\mathrm{o}}+\beta_3^{\mathrm{o}}\ge W\).
\item\label{part:ordinary-test} \textup{(Ordinary test)} \(L+s\ge U\), or the multiset belongs to the family
\(\exc\) in Table~\ref{tab:exception}.
\item\label{part:ordinary-cost} Every minimum-cost merge tree is optimal at every \(C\ge L\).
\end{conditions}
Moreover, each multiset in \(\exc\) admits a universally optimal tree
with the listed join weights.
\end{theorem}

\noindent\begin{minipage}{\linewidth}
\makeatletter\def\@captype{table}\makeatother
\setlength{\abovecaptionskip}{0pt}
\centering
\caption{The family \(\exc\). Exponents denote multiplicities.}\label{tab:exception}
\small
\begin{tabular}{@{}cll@{}}
\toprule
\(n\) & Weights & Join weights\\
\midrule
4 & \((L^4)\)                      & \(2L,2L,W\)\\
4 & \((s,L^3)\)                    & \(s+L,2L,W\)\\
4 & \((s^3,L)\), \(L<2s\)          & \(2s,s+L,W\)\\
5 & \((L^5)\)                      & \(2L,2L,3L,W\)\\
5 & \((s,L^4)\)                    & \(s+L,2L,s+2L,W\)\\
5 & \((s^3,(2s)^2)\)               & \(2s,3s,4s,W\)\\
6 & \((s^5,2s)\)                   & \(2s,2s,3s,4s,W\)\\
7 & \((L^7)\)                      & \(2L,2L,2L,3L,4L,W\)\\
\bottomrule
\end{tabular}
\end{minipage}\par\medskip

In Section~\ref{sec:ordinary}, we prove the equivalence of
(\ref{part:ordinary-tree})--(\ref{part:ordinary-test}) in
Theorem~\ref{thm:ordinary}. In Section~\ref{sec:delete}, we characterize
the multisets of weights that admit a universally optimal merge tree.
Section~\ref{sec:least} considers a common generalization of these two
problems. What is the least \(K\) for which there exists a merge tree
optimal at every \(C\ge K\)?

A capacity \(K\) is a \emph{starting capacity} for a merge tree \(H\)
if \(H\) is optimal at every \(C\ge K\). We then say that \(H\) is
\emph{optimal from \(K\)}. We call \(K\) a starting capacity for \(I\)
if some merge tree on \(I\) is optimal from \(K\).

Since \(W\) always suffices, every tree has a \emph{least starting
capacity}. The least starting capacity for \(I\) is zero precisely when
the weights are admissible and at most \(L\) precisely when they are
ordinarily admissible.

The key observation is that whenever \(n\ge2\) and \(L+s\ge U\),
deleting item \(n\) preserves the starting capacities of the item
set (Lemma~\ref{lem:delete}). Starting with \(I\), we repeat this
deletion as long as possible, recomputing \(n,L,s,U\) after each
deletion. We call the remaining set
\(I_{\mathrm{res}}\) the \emph{residual set}.
In particular, \(I_{\mathrm{res}}=I\) if no deletion is possible.

\begin{theorem}[Least starting capacity]\label{thm:cutoff}\leavevmode
\begin{conditions}
\item\label{part:cutoff-zero} The least starting capacity for \(I\) is
zero if and only if \(I_{\mathrm{res}}\) is a singleton or its weights
belong to \(\exc\).
\item\label{part:cutoff-positive} Suppose the least starting capacity for
\(I\) is positive. Let \(a\le D\) be the loads of an optimal two-bin
partition of \(I_{\mathrm{res}}\). Then \(a\) is the least starting
capacity for \(I\). The capacities \(a-1\) and \(D\) are incompatible
on \(I\), and
\[
 \beta_3^{\mathrm{o}}(I_{\mathrm{res}})<a\le D\le 2a-3,\qquad
 I_{\mathrm{res}}=I_{\le a-1}=I_{\le D},
\]
where \(I_{\le t}:=\{i\in I:w_i\le t\}\) for \(t\ge0\).
\end{conditions}
\end{theorem}

The incompatible pair in Theorem~\ref{thm:cutoff}(\ref{part:cutoff-positive})
suggests a natural question. Can we determine whether \(K\) is a starting
capacity for \(I\) by testing pairs of capacities for compatibility?
If so, which pairs?

\begin{theorem}[Two-capacity theorem]\label{thm:pair}
Let \(K\in\mathbb Z_{\ge0}\). Then \(K\) is a starting capacity for
\(I\) if and only if each pair \(K\le C<D<2C\) admits a merge tree
optimal at both capacities. Moreover, for each such pair \(C,D\),
there exist four items for which \(C\) and \(D\) are incompatible,
but every other pair of nonnegative integer capacities is compatible.
\end{theorem}

The latter assertion of Theorem~\ref{thm:pair} shows that the pairs
\(K\le C<D<2C\) form the unique smallest family of capacity pairs
sufficient to test all inputs.

Having determined when some merge tree is optimal from \(K\), we ask
how soon we can guarantee optimality for every minimum-cost merge tree.
In Section~\ref{sec:huffman}, we show that it suffices to consider a
single Huffman tree. We also complete the proof of
Theorem~\ref{thm:ordinary} by establishing
(\ref{part:ordinary-cost}). Finally, in Section~\ref{sec:capacity-sets},
we ask to what extent Theorem~\ref{thm:pair} generalizes to other sets
of capacities.

\section{Ordinary optimality}\label{sec:ordinary}

A \emph{merge} replaces two bins by their union. Its inverse, a
\emph{split}, divides one bin into two nonempty parts.
A partition \(Q\) \emph{coarsens} \(P\) if every bin of \(P\)
is contained in a bin of \(Q\). For any merge tree \(H\) and
\(C\le D\), \(H_D\) coarsens \(H_C\), since every clade allowed
at \(C\) is also allowed at \(D\).

\begin{lemma}\label{lem:nested}
A tree optimal at every capacity in a finite set \(\mathcal C\)
exists if and only if we can choose optimal packings \(P_C\) for
\(C\in\mathcal C\) such that \(P_D\) coarsens \(P_C\) whenever \(C\le D\).
In particular, any single capacity admits an optimal tree.
\end{lemma}

\begin{proof}
If \(H\) is optimal at every \(C\in\mathcal C\), take \(P_C=H_C\).
Conversely, list the packings \(P_C\) in increasing order of \(C\), with
the singleton partition at the start and \(\{I\}\) at the end. Each
partition coarsens the preceding one and hence can be obtained from it
by merging two bins at a time. The singletons and all bins obtained
by these merges form a merge tree \(H\). For each \(C\in\mathcal C\), every bin of
\(P_C\) is an allowed clade of \(H\), so \(H_C\) coarsens \(P_C\).
Thus \(B_C\leq |H_C|\leq |P_C|=B_C\), as desired.
\end{proof}

\begin{lemma}\label{lem:sep}
Let \(n\ge3\) and let \(P,Q\) be partitions of \(I\) into three and
two bins, respectively.
If \(C\ge\load(P)\), \(D\ge\load(Q)\) and \(C+D<W\), then
\(B_C=3\), \(B_D=2\) and \(C,D\) are incompatible.
\end{lemma}

\begin{proof}
Both capacities are ordinary and \(C<W-D\le W/2\le D<W\), giving
the stated counts. If \(H\) were optimal at both capacities, then
\(H_D\) would be obtained by merging two bins of \(H_C\).
The unchanged bin would weigh at most
\(C\) and the merged bin at most \(D\), contradicting \(C+D<W\).
\end{proof}

\begin{lemma}\label{lem:induction}
Suppose \(L+s<U\). Then either the weights belong to \(\exc\), or
there exist partitions \(P,Q\) into three and two bins, respectively,
with \(\load(P)+\load(Q)<W\).
\end{lemma}

\begin{proof}
Since \(W-\load(Q)\) is the smaller load in \(Q\), we seek partitions
\(P,Q\) such that both bins of \(Q\) weigh more than \(\load(P)\).

Suppose we partition \(I\) into four groups of weights \(w\le x\le y\le z\).
We list the bin loads, with sums indicating the merges. Take
\[
        P=(w+x,y,z),\qquad Q=(w+z,x+y).
\]
Then \(\load(P)<W-\load(Q)\) precisely when \(w<y\), \(x<z\) and \(z<x+y\).

Observe that \(z<x+y\) is precisely the hypothesis \(L+s<U\) applied
to the four group weights. We therefore seek to preserve this inequality
as we merge groups.
Start with the singleton partition. Writing the weights of the current
\(m\) groups as \(a_1\le\cdots\le a_m\), we maintain
\[
        a_m<a_2+\cdots+a_{m-1}.
\]
Initially \(m=n\), and the inequality holds by \(L+s<U\), which also gives \(n\ge4\).

While \(m\ge5\), consider merging the groups of weights \(a_2,a_3\).
If \(a_2+a_3\le a_m\), the inequality is preserved since the smallest
and largest weights remain unchanged. Otherwise, the new largest
weight is \(a_2+a_3\), so we require
\[
        a_2+a_3<a_4+\cdots+a_m.
\]
This holds unless \(m=5\) and \(a_2=a_3=a_4=a_5\). Except in this case,
perform the merge, relabel the groups in nondecreasing order of weight
and repeat.

In the exceptional case the five groups have weights \((s,t,t,t,t)\).
If all are singletons, the weights are \((s,t^4)\in\exc\). Otherwise,
instead of merging two groups of weight \(t\), split a nonsingleton
group of weight \(t\) into two groups of weights \(u\le v\) and merge
each with a different group of weight \(t\). The resulting four groups
have weights \(s,t,t+u,t+v\), with \(t+v<2t<t+(t+u)\), as required.

We thus obtain four groups of weights \(s\le x\le y\le z<x+y\).
It remains to consider the cases \(y=s\) and \(x=z\).
If \(y=s\), then \(x=y=s\) and \(z<2s\). Thus all four groups
are singletons and the weights are \((s^3,z)\in\exc\).

In the remaining case, \(x=y=z>s\).
If all four groups are singletons, the weights are \((s,x^3)\in\exc\).
Otherwise split a nonsingleton group into two groups of weights
\(s\le u\le v\), so \(u+v=x\). Take
\[
        P=(s+x,x,x),\qquad Q=(x+s+u,x+v).
\]
Both bins of \(Q\) weigh more than \(\load(P)\) unless \(v=s\). In this
case \(u=v=s\) and \(x=2s\), so each of the other two groups is
either \((2s)\) or \((s,s)\).
Hence the weights are \((s^3,(2s)^2)\), \((s^5,2s)\) or \((s^7)\),
all in \(\exc\).
\end{proof}

When the construction in Lemma~\ref{lem:induction} gives partitions \(P,Q\),
their maximum loads are incompatible ordinary capacities by Lemma~\ref{lem:sep}.
We now show that each exceptional multiset admits a tree optimal at every
capacity, even below \(L\). To this end, we express \(|H_C|\) in terms
of the join weights of \(H\).

In a merge tree \(H\), the merge forming a join \(A\) has weight \(w(A)\).
For \(1\le k<n\), let \(M_k=M_k(H)\) be the \(k\)th largest join weight
of \(H\), counted with multiplicity. The \emph{join vector}
\((M_{n-1},\ldots,M_1)\) lists these weights in nondecreasing order.
This is the weight sequence of Glassey and Karp~\cite[p.~370]{glassey}
and, for unit weights, the clade size sequence studied by Fischer,
Hamann and Wicke~\cite[Section~2.1]{fischer}.

Every join outweighs each of its proper subclades, so starting with
the singleton partition, we may form \(H\) by performing the merges
in this order, breaking ties arbitrarily. The merge leaving \(k\)
bins has weight \(M_k\). Performing all merges of weight at most
\(C\) gives \(H_C\), so
\begin{equation}
     |H_C|=n-\#\{k:M_k\le C\}. \label{eq:tree-threshold}
\end{equation}

\begin{proposition}\label{prop:join-minima}
For \(1\le k<n\), we have \(\beta_k=\min_H M_k(H)\).
A merge tree is universally optimal if and only if it attains all
these minima simultaneously.
\end{proposition}

\begin{proof}
By \eqref{eq:tree-threshold} and the definition of \(\beta_k\),
for \(1\le k<n\) we have
\[
\begin{aligned}
 |H_C|\le k &\iff M_k\le C,\\
 B_C\le k &\iff \beta_k\le C.
\end{aligned}
\]
Since \(B_C\le |H_C|\) at every capacity, we have \(\beta_k\le M_k\).
If \(H\) is optimal at \(\beta_k\), then \(|H_{\beta_k}|=B_{\beta_k}\le k\),
so \(M_k\le\beta_k\). Such a tree exists by Lemma~\ref{lem:nested}.

If \(H\) is universally optimal, then it is optimal at every \(\beta_k\)
and hence attains all these minima simultaneously.
Conversely, suppose \(M_k=\beta_k\) for every \(1\le k<n\).
If \(B_C=k<n\), then \(M_k=\beta_k\le C\), so \(|H_C|\le k=B_C\)
by \eqref{eq:tree-threshold}. If \(B_C=n\), every tree is optimal at \(C\).
\end{proof}

\begin{lemma}\label{lem:exceptional}
Every multiset in \(\exc\) is admissible.
\end{lemma}

\begin{proof}
For each multiset in Table~\ref{tab:exception}, repeatedly merging
the two lightest bins (Huffman's algorithm, see Section~\ref{sec:huffman})
gives a merge tree \(H\) with the listed join vector.
By Proposition~\ref{prop:join-minima}, it suffices to show that
\(\beta_k\ge M_k\) for \(1\le k<n\).

For \((s,L^{n-1})\) with \(n=4,5\), including \(s=L\), the first
possible merge is at \(s+L\). Below \(2L\) the last \(n-1\) items
must lie in distinct bins. For \(n=5\), two bins require one to
contain at least three items, of total weight at least \(s+2L\).

For \((s^3,L)\) with \(s<L<2s\), the first possible merge is at \(2s\).
With two bins, either the largest item shares a bin or the three
smaller items lie together. Thus
\(\beta_2=\min\{s+L,3s\}=s+L\).

In the last three rows no two items fit together below \(2s\).
Thus \(\beta_k\ge 2s\ge L\) for \(k<n\). Since \(W=7s\) and every
load is a multiple of \(s\), the pigeonhole principle gives
\(\beta_3\ge s\lceil 7/3\rceil=3s\) and
\(\beta_2\ge s\lceil 7/2\rceil=4s\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ordinary}]
Since the set of merge trees on \(I\) is finite and nonempty, a
minimum-cost merge tree exists. Thus (\ref{part:ordinary-cost}) implies
(\ref{part:ordinary-tree}). We defer the proof that (\ref{part:ordinary-tree})
implies (\ref{part:ordinary-cost}) to Section~\ref{sec:huffman}.

(\ref{part:ordinary-tree}) \(\Rightarrow\) (\ref{part:ordinary-pair})
is immediate since both capacities are ordinary.
If \(\beta_2^{\mathrm{o}}+\beta_3^{\mathrm{o}}<W\), then \(n\ge3\) and
these two capacities are incompatible by Lemma~\ref{lem:sep}.
This proves (\ref{part:ordinary-pair}) \(\Rightarrow\) (\ref{part:ordinary-sum}).
If (\ref{part:ordinary-test}) fails,
Lemma~\ref{lem:induction} gives
\(\beta_3^{\mathrm{o}}+\beta_2^{\mathrm{o}}\le\load(P)+\load(Q)<W\),
proving (\ref{part:ordinary-sum}) \(\Rightarrow\) (\ref{part:ordinary-test}).

For (\ref{part:ordinary-test}) \(\Rightarrow\) (\ref{part:ordinary-tree}),
Lemma~\ref{lem:exceptional} settles the case of \(\exc\) and proves the
final assertion. The case \(n\le2\) is immediate.
Suppose \(n\ge3\) and \(L+s\ge U\).

For \(C\ge W\), every tree is optimal. For \(U\le C<W\),
\(\{\{n\},I'\}\) is an optimal packing at \(C\), so we take \(\{n\}\)
and \(I'\) as the root children of \(H\).

It remains to consider \(L\le C<U\). Since \(L+s\ge U>C\), item \(n\)
must stand alone, and the remaining items weigh \(U>C\) in total.
Thus \(B_C\ge3\). Since \(U-s\le L\), taking \(\{1\}\) and
\(I'\setminus\{1\}\) as the children of \(I'\) gives \(|H_C|=B_C=3\).
The remaining subtree may be arbitrary.
\end{proof}

\subsection*{Full optimal chains}

We call a sequence \(P_n,\ldots,P_1\) a \emph{full optimal chain} if
each \(P_k\) is an optimal \(k\)-bin partition and each \(P_{k-1}\)
is obtained by merging two bins of \(P_k\).

\begin{corollary}\label{cor:partition-chain}
Let \(n\ge3\). The following are equivalent.
\begin{conditions}
\item\label{part:chain-ordinary} The weights are ordinarily admissible.
\item\label{part:chain-full} A full optimal chain exists.
\item\label{part:chain-merge} Some optimal three-bin partition can be
merged into an optimal two-bin partition.
\end{conditions}
\end{corollary}

\begin{proof}
The implication (\ref{part:chain-full}) \(\Rightarrow\) (\ref{part:chain-merge})
is immediate. For (\ref{part:chain-merge}) \(\Rightarrow\) (\ref{part:chain-ordinary}),
the unchanged bin weighs at most \(\beta_3^{\mathrm{o}}\) and the merged bin at most
\(\beta_2^{\mathrm{o}}\). Thus \(\beta_2^{\mathrm{o}}+\beta_3^{\mathrm{o}}\ge W\),
so the weights are ordinarily admissible by Theorem~\ref{thm:ordinary}.

For (\ref{part:chain-ordinary}) \(\Rightarrow\) (\ref{part:chain-full}),
let \(H\) be optimal at every ordinary capacity.
Perform its merges in nondecreasing order of
join weight, writing \(P_k\) for the partition with \(k\) bins.
Then \(\load(P_n)=L=\beta_n^{\mathrm{o}}\). For \(k<n\), the last
merge has weight \(M_k\) and no earlier merge is heavier.
Thus \(\load(P_k)=\max\{L,M_k\}\). By \eqref{eq:tree-threshold}, this
is the first ordinary capacity at which \(H\) uses at most \(k\) bins.
Since \(H\) is optimal at every ordinary capacity, \(\load(P_k)=\beta_k^{\mathrm{o}}\).
\end{proof}

Stein and Zhong~\cite[pp.~9:2--9:4]{stein-zhong} consider
grouping jobs into bags before the number of machines is known.
Condition~(\ref{part:chain-merge}) asks whether three such bags can be
scheduled optimally on both two and three machines without splitting
any bag. Their construction with \(2M\) unit jobs and \(M\geq3\) bags
implies that no full optimal chain exists for an even number of unit
items greater than or equal to six.

A merge from an optimal three-bin partition to an optimal two-bin
partition need not extend to a full optimal chain.

\begin{example*}
Take \((1,2,2,2,2)\). Consider the following merges, where we list the bin loads.
\[
\begin{aligned}
(4,4,1)&\longrightarrow(5,4),\\
(4,3,2)&\longrightarrow(5,4).
\end{aligned}
\]
Both merge an optimal three-bin partition into an optimal two-bin
partition. However, only the second extends to a full optimal chain.
Indeed, every optimal four-bin partition has loads \((3,2,2,2)\),
which we obtain by splitting the bin of load \(4\) in \((4,3,2)\),
whereas any split of \((4,4,1)\) leaves a bin of load \(4\).
\end{example*}

\begin{corollary}\label{cor:prescribed}
Let \(n\ge4\). Suppose a merge takes an optimal three-bin partition
\(P_3\) to an optimal two-bin partition \(P_2\). This merge extends to a full
optimal chain if and only if at most one bin of \(P_3\)
weighs more than \(\beta_4^{\mathrm{o}}\).
\end{corollary}

\begin{proof}
If two bins of \(P_3\) weigh more than \(\beta_4^{\mathrm{o}}\),
no single split gives an optimal four-bin partition.

Conversely, suppose at most one bin of \(P_3\) weighs more than
\(\beta_4^{\mathrm{o}}\). The prescribed merge gives
\(\beta_3^{\mathrm{o}}+\beta_2^{\mathrm{o}}\ge W\), so the weights
pass the ordinary test by Theorem~\ref{thm:ordinary}.

Suppose \(L+s\ge U\). Isolating a largest and a smallest item gives
\(\beta_3^{\mathrm{o}}=L\). Thus \(\beta_k^{\mathrm{o}}=L\) for every
\(k\ge3\). Since splitting cannot increase the maximum load, any
sequence of splits from \(P_3\) to the singleton partition gives a
full optimal chain.

Otherwise, the weights belong to \(\exc\). We claim that it suffices
to obtain an optimal four-bin partition. This is immediate for \(n\le5\).
For \(n\ge6\), only the last two rows of Table~\ref{tab:exception}
apply, and in both cases \(\beta_k^{\mathrm{o}}=2s\) for \(4\le k<n\).
Thus all subsequent splits may again be arbitrary.

Write \(P_3=\{A,B,D\}\), where \(A\) is nonsingleton and
\(w(B),w(D)\le\beta_4^{\mathrm{o}}\). This is possible since
\(n\ge4\) and \(L\le\beta_4^{\mathrm{o}}\).
We claim that any split \(A=X\sqcup Y\)
into nonempty parts gives an optimal partition \(P_4=\{X,Y,B,D\}\).
Otherwise, we may assume \(w(X)>\beta_4^{\mathrm{o}}\). Since
\(w(B)\le\beta_4^{\mathrm{o}}<w(X)\), we have \(w(B\cup Y)<w(A)\).
Thus every bin of \(\{X,B\cup Y,D\}\) weighs less than
\(w(A)=\load(P_3)\), contradicting the optimality of \(P_3\).
\end{proof}

\section{Universal optimality}\label{sec:delete}

If \(L+s<U\), every tree with \(\{n\}\) as a root child uses three
bins at \(U-1\), since both children of \(I'\) fit but \(I'\) does
not. Yet \(\{1,n\}\) and its complement fit into two bins.
If \(L+s\ge U\), item \(n\) must stand alone below \(U\).

\begin{lemma}\label{lem:delete}
Suppose \(n\ge2\) and \(L+s\ge U\).
\begin{conditions}
\item\label{part:delete} Let \(H\) be a merge tree on \(I\). Delete leaf
\(n\), replacing its parent by the remaining child, to obtain a tree
\(H'\) on \(I'\). If \(H\) is optimal at \(C\), then so is \(H'\).
\item\label{part:restore} Let \(H'\) be a merge tree on \(I'\). Attach
leaf \(n\) at a new root to obtain a tree \(H\) on \(I\). If \(H'\)
is optimal at \(C\), then so is \(H\).
\end{conditions}
In particular, \(I\) and \(I'\) have the same starting capacities
and the same incompatible pairs of capacities.
\end{lemma}

\begin{proof}
(\ref{part:delete}) For \(U\le C\), we have \(H'_C=\{I'\}\), so every
merge tree on \(I'\) is optimal at \(C\).

For \(C<U\), every packing on \(I\) contains \(\{n\}\), since \(L+s\ge U>C\).
Removing \(\{n\}\) gives a bijection between the packings on \(I\) and \(I'\).
Since every packing loses exactly one bin, optimality is preserved.
Thus \(H_C\setminus\{\{n\}\}\) is an optimal packing on \(I'\).
Its bins remain allowed clades of \(H'\), so \(H'_C\) coarsens this
packing and is therefore optimal.

(\ref{part:restore}) For \(W\le C\), we have \(H_C=\{I\}\). Next, for
\(U\le C<W\), since the root children of \(H\) are \(\{n\}\) and \(I'\),
we have \(H_C=\{\{n\},I'\}\). Thus \(H\) is optimal at every \(C\ge U\).

For \(C<U\), we have \(H_C=H'_C\cup\{\{n\}\}\) by construction.
Hence, by the bijection in (\ref{part:delete}), \(H_C\) is optimal
whenever \(H'_C\) is optimal.

Since the same constructions work for every \(C\), the remaining assertions follow.
\end{proof}

\begin{lemma}\label{lem:forced-root}
If \(C<L\) and \(I'\) can be split into two bins of load at most
\(C\), every tree optimal at both \(C\) and \(\max\{C,U\}\) has root
children \(\{n\}\) and \(I'\).
\end{lemma}

\begin{proof}
Let \(H\) be optimal at both capacities. The given split shows that
\(B_C\le3\) and every item of \(I'\) weighs at most \(C\).
At \(D=\max\{C,U\}<W\), we have \(B_D=2\).

Suppose the root child \(A\) containing \(n\) is nonsingleton, with
sibling \(B\). Since \(w(A)>L>C\), \(A\) must split at \(C\).
Thus \(B\) must remain intact, so \(w(B)\le C<L\). Hence
\[
    w(A)=W-w(B)>W-L=U.
\]
Thus \(w(A)>D\), so \(A\) must split at \(D\), giving
\(|H_D|\ge3\), contradicting \(B_D=2\).
\end{proof}

\begin{samepage}
\begin{theorem}[Universal optimality]\label{thm:main}
Suppose the weights take at least three distinct values.
\begin{conditions}
\item\label{part:main-admissible} The weights are admissible if and only if
\(L+s\ge U\) and the weights on \(I'\) are admissible.
\item\label{part:main-root} If the weights are admissible, then \(w_{n-1}<L\).
Every universally optimal tree has root children \(\{n\}\) and
\(I'\), and the subtree on \(I'\) is universally optimal.
\end{conditions}
\end{theorem}
\end{samepage}

\begin{proof}
(\ref{part:main-admissible}) No multiset in \(\exc\) has three distinct weights.
Thus admissibility requires \(L+s\ge U\) by Theorem~\ref{thm:ordinary}.
Under this inequality Lemma~\ref{lem:delete} gives the equivalence.

(\ref{part:main-root}) Suppose the weights are admissible. By (\ref{part:main-admissible}), \(L+s\ge U\).
Choose \(i\) with \(s<w_i<L\). Isolating \(i\) in \(I'\) gives loads
\(w_i<L\) and \(U-w_i\le L+s-w_i<L\). Thus \(w_{n-1}\le\max\{w_i,U-w_i\}<L\).
Furthermore, the same split satisfies the hypothesis of
Lemma~\ref{lem:forced-root} at \(C=L-1\), forcing the root children
to be \(\{n\}\) and \(I'\). Lemma~\ref{lem:delete}(\ref{part:delete}) gives the universal
optimality of the subtree on \(I'\).
\end{proof}

\begin{definition}
Suppose the weights are admissible. Starting with \(I\), repeatedly
delete item \(n\) while at least three distinct weights remain.
The remaining multiset of weights is the \emph{core}.
\end{definition}

Suppose the weights are admissible and take at least three distinct values.
By Theorem~\ref{thm:main}(\ref{part:main-admissible}) and
Lemma~\ref{lem:delete}(\ref{part:restore}), the map
\[
    H'\longmapsto H'\cup\{\{n\},I\}
\]
takes universally optimal trees on \(I'\) to universally optimal trees on \(I\).
By Theorem~\ref{thm:main}(\ref{part:main-root}), every universally optimal
tree on \(I\) is of this form. Thus the map is a bijection, with deletion
as its inverse.
Iterating then gives a bijection between the universally optimal trees on
\(I\) and those on the core.

\begin{theorem}[Admissible cores]\label{thm:catalogue}
A multiset with at most two distinct weights is admissible exactly
when \(n\le3\), it belongs to \(\exc\), or
it has the form
\[
  (s^{n-1},L),\qquad n\in\{4,5,6,8\},\qquad L\ge(n-2)s.
\]
In particular, equal weights are admissible exactly for
\(n\in\{1,2,3,4,5,7\}\).
\end{theorem}

\begin{proof}
For both \(n=3\) and \(n=2\), we have \(L+s\ge U\). Thus, by
Lemma~\ref{lem:delete}, successive deletions reduce admissibility
to the case \(n=1\), which is immediate.
By Theorem~\ref{thm:ordinary}, all members of \(\exc\) are admissible
and admissibility outside \(\exc\) requires \(L+s\ge U\).
For \(n\ge4\), a repeated maximum gives \(U\ge L+2s>L+s\).
Thus equal weights are admissible exactly when \(n\le3\) or
\(n\in\{4,5,7\}\), the latter cases coming from \(\exc\).

For \(n\ge4\) outside \(\exc\), this leaves \((s^{n-1},L)\) with
\(L+s\ge(n-1)s\). By Lemma~\ref{lem:delete}, admissibility reduces to
that of \(n-1\) items of equal weight, which holds exactly for
\(n-1\in\{3,4,5,7\}\).
\end{proof}

\section{The least starting capacity}\label{sec:least}

\begin{lemma}\label{lem:balanced}
Let \(H\) be a merge tree on \(n\ge2\) items whose root children
have weights \(x\le y\). If the root children form an optimal
two-bin partition, then \(x\) is a starting capacity for \(H\).
Otherwise, \(y\) is the least starting capacity for \(H\).
\end{lemma}

\begin{proof}
The two root children form an optimal packing at every \(y\le C<W\),
and for \(C\ge W\), we have \(H_C=\{I\}\). Thus \(y\) is a starting
capacity for \(H\).

If \(y>\beta_2^{\mathrm{o}}\), then two bins suffice at \(y-1\),
but the child of weight \(y>L\) must split. Hence \(y\) is the least
starting capacity for \(H\).

Now suppose \(y=\beta_2^{\mathrm{o}}\). It remains to show optimality
at \(x\le C<y\). If the heavier child is a singleton, then
\(|H_C|=B_C=2\). Otherwise, let its two children have weights
\(y_1\le y_2\). Both must weigh at most \(x\), for otherwise \(y_2>x\)
and the child of weight \(y_2\) and its complement form a two-bin
partition with loads
\[
   y_2<y,\qquad x+y_1<y_2+y_1=y,
\]
contradicting \(y=\beta_2^{\mathrm{o}}\). Thus \(H_C\) has loads
\(x,y_1,y_2\) and \(L\le x\le C\). Since \(C\) is ordinary and
\(C<y=\beta_2^{\mathrm{o}}\), two bins do not suffice.
Hence \(|H_C|=B_C=3\).
\end{proof}

Recall that \(I_{\mathrm{res}}\) is obtained by repeatedly deleting
item \(n\) while \(n\geq2\) and \(L+s\geq U\), recomputing these
quantities after each deletion. By repeated application of
Lemma~\ref{lem:delete}, \(I\) and \(I_{\mathrm{res}}\) have the same
starting capacities and incompatible pairs. We shall use this fact
without further mention throughout the remainder of this section.

\begin{example}\label{ex:root-loads}
Take \((2,2,3,3,8)\). An optimal two-bin partition has loads \(8,10\),
so Lemma~\ref{lem:balanced} gives \(8\) as a starting capacity.
We can do better by applying the same lemma after deletion.
Since \(8+2=10\), we may delete the largest item, leaving the
residual weights \((2,2,3,3)\). Pairing each \(2\) with a \(3\)
gives two bins of load \(5\), so Lemma~\ref{lem:balanced} now gives
\(5\) as a starting capacity for the original five items. In fact,
\(5\) is the least starting capacity, since \(4\) and \(5\) are
incompatible by Example~\ref{ex:obstruction}.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:cutoff}]
(\ref{part:cutoff-zero}) If \(I_{\mathrm{res}}\) is a singleton or its
weights belong to \(\exc\),
admissibility follows immediately. Conversely, suppose the weights on
\(I_{\mathrm{res}}\) are admissible. If \(I_{\mathrm{res}}\) is a singleton,
we are done. Otherwise, \(|I_{\mathrm{res}}|\ge2\) and since no further
deletion is possible, \(L+s<U\) on \(I_{\mathrm{res}}\). Thus the weights
belong to \(\exc\) by Theorem~\ref{thm:ordinary}.

(\ref{part:cutoff-positive}) Note that \(D=\beta_2^{\mathrm{o}}(I_{\mathrm{res}})\)
and \(a=w(I_{\mathrm{res}})-D\). Taking the two bins as the root
children of a merge tree, we see by Lemma~\ref{lem:balanced} that
\(a\) is a starting capacity for \(I_{\mathrm{res}}\).

By (\ref{part:cutoff-zero}), \(I_{\mathrm{res}}\) is not a singleton
and its weights lie outside \(\exc\). Since no further deletion is
possible, the ordinary test fails on \(I_{\mathrm{res}}\).
By Theorem~\ref{thm:ordinary},
\[
 \beta_3^{\mathrm{o}}(I_{\mathrm{res}})+D
 < w(I_{\mathrm{res}})=a+D.
\]
Thus there exists a partition of \(I_{\mathrm{res}}\) into three
bins of load at most \(a-1\). Since
\((a-1)+D<w(I_{\mathrm{res}})\), Lemma~\ref{lem:sep} gives
incompatibility at \(a-1\) and \(D\). Hence \(a\) is the least
starting capacity.

The same three-bin bound gives \(a+D=w(I_{\mathrm{res}})\le3(a-1)\),
so \(D\le2a-3\), and every item in \(I_{\mathrm{res}}\) weighs at most
\(a-1\). Now consider any \(i\notin I_{\mathrm{res}}\). Since all items
of \(I_{\mathrm{res}}\) were still present when \(i\) was deleted, the
deletion rule gives
\[
 w_i+s\ge w(I_{\mathrm{res}})=a+D.
\]
Since \(s\le a-1\), we have \(w_i>D\). Hence
\(I_{\mathrm{res}}=I_{\le a-1}=I_{\le D}\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
If \(K\) is a starting capacity for \(I\), a single tree works for
all the stated pairs. Conversely, suppose \(K\) is not a starting
capacity for \(I\), and let \(a\) be the least one. Then \(K<a\).
By Theorem~\ref{thm:cutoff}(\ref{part:cutoff-positive}), \(C=a-1\)
is incompatible with some \(D\) satisfying \(a\le D\le2a-3\).
Hence \(K\le C<D<2C\), proving the converse by contraposition.

For the final assertion, fix \(K\le C<D<2C\). To obtain the
incompatibility of \(C\) and \(D\) by Lemma~\ref{lem:sep}, we seek
four weights \(w\le x\le y\le z\le C\) of total weight \(C+D+1\)
satisfying
\[
       w+x=C,\qquad x+y=D.
\]
Then \(w+z=C+1\le D\), so \(z=x+1\). Since \(x\le y\le x+1\)
and \(x+y=D\), take
\[
       w=C-x,\qquad x=\lfloor D/2\rfloor,\qquad
       y=\lceil D/2\rceil=D-x,\qquad z=x+1.
\]
Then \(1\le w\le x\le y\le z\le C\). The partitions \(P=(w+x,y,z)\)
and \(Q=(w+z,x+y)\) have maximum loads \(C\) and \(D\), respectively.
Since \(C+D<W\), Lemma~\ref{lem:sep} gives incompatibility.

Next, we construct two trees, the first optimal at every capacity
except \(D\) and the second at every capacity except \(C\).
Pairing \(w,x\) and \(y,z\) gives the join vector \((C,D+1,W)\),
while pairing \(w,z\) and \(x,y\) gives \((C+1,D,W)\). Below \(C\),
no pair fits. For \(C\le E<D\), we have \(B_E=3\), since \(P\)
is a packing at capacity \(E\) and any two-bin partition must place
two of \(x,y,z\) together. For \(D\le E<W\), we have \(B_E=2\). Thus the first tree
misses only \(D\) and the second only \(C\). For every other pair of
capacities, at least one of these trees is optimal at both.
\end{proof}

\begin{corollary}\label{cor:attaining}
Let \(a>0\) be the least starting capacity for \(I\), and let
\(K\ge a\) be an integer.
The trees on \(I\) optimal from \(K\) are precisely those obtained
as follows. Take any merge tree on \(I_{\le K}\) whose root children
have weights \(x\le y\) satisfying
\[
                y\le\max\{K,\beta_2^{\mathrm{o}}(I_{\le K})\}.
\]
Then attach the items outside \(I_{\le K}\) in increasing order
of weight, each as a leaf at a new root.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:cutoff}, \(I_{\mathrm{res}}\subseteq I_{\le K}\).
We stop the deletion procedure as soon as only \(I_{\le K}\) remains.
Since the ordinary test fails on \(I_{\mathrm{res}}\), at least four
items remain.

Before each deletion, let \(L,s,U\) refer to the current weights.
Split the items other than the largest into two nonsingleton bins.
Each weighs at most \(U-2s<L\). A tree optimal from \(K\) is
optimal at both \(L-1\) and \(\max\{L-1,U\}\).
Lemma~\ref{lem:forced-root} therefore forces the deleted leaf to
be a root child. By Lemma~\ref{lem:delete}, deletion and restoration
preserve optimality from \(K\). Since the deleted leaf is necessarily
a root child, these operations are inverse to each other. Iterating
gives a bijection between the trees optimal from \(K\) on \(I\)
and those on \(I_{\le K}\).

It remains to determine which trees on \(I_{\le K}\) are optimal
from \(K\). Let \(H\) be a merge tree on \(I_{\le K}\) whose root
children have weights \(x\le y\).

Suppose that \(H\) is optimal from \(K\). If
\(y>\beta_2^{\mathrm{o}}(I_{\le K})\), then \(y\) is the least starting
capacity for \(H\) by Lemma~\ref{lem:balanced}, so \(y\le K\). Hence
\[
 y\le\max\{K,\beta_2^{\mathrm{o}}(I_{\le K})\}.
\]

Conversely, suppose that the displayed inequality holds. If
\(y\le K\), then \(H\) is optimal from \(K\) by Lemma~\ref{lem:balanced}.
Otherwise, \(y=\beta_2^{\mathrm{o}}(I_{\le K})\), so by the same
lemma it suffices to show that \(x\le K\).

If \(I_{\le K}=I_{\mathrm{res}}\), then \(x=a\le K\) by
Theorem~\ref{thm:cutoff}(\ref{part:cutoff-positive}). Otherwise, the
next item in the deletion procedure has weight \(L\le K\) and
satisfies \(L+s\ge w(I_{\le K})-L\). Either it stands alone or its
bin weighs at least \(L+s\), leaving at most \(L\) in the other bin.
In either case, \(x\le L\le K\).
\end{proof}

Let \(a>0\) and \(D=\beta_2^{\mathrm{o}}(I_{\mathrm{res}})\) be as
in Theorem~\ref{thm:cutoff}(\ref{part:cutoff-positive}), and suppose
\(a\le K\le D\). Then \(I_{\le K}=I_{\mathrm{res}}\), so the bound in
Corollary~\ref{cor:attaining} reduces to \(y\le D\), or equivalently
\(y=D\). Thus the characterization in Corollary~\ref{cor:attaining}
is independent of \(K\) throughout this interval. In particular, a tree
is optimal from \(K\) if and only if it is optimal from \(a\). In each
such tree, \(I_{\mathrm{res}}\) is a clade whose children form an
optimal two-bin partition.

\begin{corollary}\label{cor:ordinary-start}
Let \(K\ge L\) be an integer. Then \(K\) is a starting capacity for
\(I\) if and only if
\begin{equation}
              \max\{K,\beta_3^{\mathrm{o}}\}+\beta_2^{\mathrm{o}}\ge W. \label{eq:start}
\end{equation}
\end{corollary}

\begin{proof}
If \(\beta_2^{\mathrm{o}}+\beta_3^{\mathrm{o}}\ge W\), both assertions
hold by Theorem~\ref{thm:ordinary}. Otherwise the ordinary test fails,
so \(I_{\mathrm{res}}=I\). By Theorem~\ref{thm:cutoff}(\ref{part:cutoff-positive}),
the least starting capacity is \(a=W-\beta_2^{\mathrm{o}}>\beta_3^{\mathrm{o}}\).
Thus \eqref{eq:start} is equivalent to
\(\max\{K,\beta_3^{\mathrm{o}}\}\ge a\), or simply \(K\ge a\), which
holds precisely when \(K\) is a starting capacity for \(I\).
\end{proof}

\subsection*{Possible values}

\begin{samepage}
\begin{theorem}\label{thm:spectrum}
For each multiset of weights, let \(a\) be its least starting capacity.
\begin{conditions}
\item\label{part:spectrum-L} For a fixed largest weight \(L\), the
possible values of \(a\) are exactly
\[
    \{0\}\ \cup\ \{a\in\mathbb Z_{\ge3}:3a<2L\ \text{or}\ a>L\}.
\]
\item\label{part:spectrum-n} For fixed \(n\ge6\), the maximum of
\(a/L\) over ordinarily admissible multisets
of \(n\) weights is \(q/(2q-1)\), where \(q=\lfloor n/2\rfloor\).
\end{conditions}
\end{theorem}
\end{samepage}

\begin{proof}
(\ref{part:spectrum-L}) Suppose \(a>0\). Since \(I_{\mathrm{res}}\)
fails the ordinary test, it contains at least four items. Thus every
three-bin partition of \(I_{\mathrm{res}}\) has a nonsingleton bin,
so \(\beta_3^{\mathrm{o}}(I_{\mathrm{res}})\ge2s\). On the other hand,
Theorem~\ref{thm:cutoff}(\ref{part:cutoff-positive}) gives
\(\beta_3^{\mathrm{o}}(I_{\mathrm{res}})\le a-1\). Hence \(a\ge2s+1\ge3\).

If \(a\le L\), the ordinary test holds on \(I\) and \(a>0\) excludes
\(\exc\). Thus \(L+s\ge U\), so \(I_{\mathrm{res}}\subseteq I'\) and
\(w(I_{\mathrm{res}})\le U\le L+s\). On the other hand,
Theorem~\ref{thm:cutoff}(\ref{part:cutoff-positive}) gives
\(w(I_{\mathrm{res}})=a+D\ge2a\). Hence
\[
       2a-L\le s<a/2,
\]
where the second inequality follows from \(a\ge2s+1\) above.
Rearranging, we obtain \(3a<2L\).

We now realize each value of \(a\) in the stated set. For \(a=0\),
take any pair \((s,L)\). For \(a\ge3\), our strategy is to first
construct a multiset with least starting capacity \(a\) and then
reintroduce the prescribed largest weight \(L\). For the former, it
suffices to construct a multiset of total weight \(2a\) admitting two
bins of load \(a\) and three bins of load less than \(a\). Indeed,
\(\beta_2^{\mathrm{o}}=a\) and \(\beta_3^{\mathrm{o}}<a\), so the ordinary
test fails and Theorem~\ref{thm:cutoff}(\ref{part:cutoff-positive}) gives
least starting capacity \(2a-a=a\).

Take four items of weights \((s,s,a-s,a-s)\), where \(1\le s<a/2\).
Pairing each item of weight \(s\) with one of weight \(a-s\) gives two
bins of load \(a\). Moving both items of weight \(s\) into a third bin
gives loads \(a-s,a-s,2s\), each less than \(a\).

Suppose \(a>L\). Taking \(s=1\) gives two items of weight \(a-1\ge L\).
Replace each by one item of weight \(L\) and \(a-L-1\) unit items.
Both partitions retain their original loads, so the least starting
capacity remains \(a\).

Finally, suppose \(3a<2L\). Since \(L>a\), we instead append an item
of weight \(L\). By Lemma~\ref{lem:delete}, this preserves the least
starting capacity provided \(L+s\ge2a\). Thus we seek a positive integer
\(s\) satisfying \(2a-L\le s<a/2\). Since \(3a<2L\), we may take
\(s=\max\{1,2a-L\}\).

(\ref{part:spectrum-n}) Since the weights are ordinarily admissible,
\(a\le L\), so (\ref{part:spectrum-L}) gives \(a/L<2/3\). We now
sharpen this bound for fixed \(n\). Fix \(n\ge6\) and put
\(q=\lfloor n/2\rfloor\). The case \(a=0\) is immediate, so suppose
\(a>0\). As in (\ref{part:spectrum-L}), we have
\(I_{\mathrm{res}}\subseteq I'\) and \(L+s\ge U\).

By Theorem~\ref{thm:cutoff}(\ref{part:cutoff-positive}), an optimal
two-bin partition of \(I_{\mathrm{res}}\) has smaller load \(a\).
Distribute the remaining items of \(I'\) arbitrarily between the two
bins. Both loads are at least \(a\). Since there are \(n-1\) items,
one bin contains at least \(\lceil(n-1)/2\rceil=q\) items. Let its
load be \(b\). Then \(s\le b/q\), so
\[
 L\ge U-s\ge a+b-s
 \ge a+b-\frac{b}{q}
 \ge a+a\left(1-\frac1q\right)
 =\frac{2q-1}{q}a.
\]
Rearranging gives \(a/L\le q/(2q-1)\), as required.

For equality, we must have \(L=U-s\), \(U=a+b\), \(s=b/q\) and
\(b=a\). Consequently,
\[
 a=qs,\qquad L=(2q-1)s.
\]
Taking \(s=1\), we therefore aim for \(a=q\) and \(L=2q-1\).
Start with two bins of \(q\) unit items each. If \(n\) is odd, we already have
\(n-1=2q\) items. If \(n\) is even, replace two unit items in one
bin by an item of weight two. Moving one unit item from each bin into
a third gives loads \(q-1,q-1,2\), each less than \(q\) since \(q\ge3\).
Thus the least starting capacity is \(q\) by the argument in
(\ref{part:spectrum-L}). Finally, appending \(L=2q-1\) preserves this
value by Lemma~\ref{lem:delete}, since \(L+s=2q=U\).
\end{proof}

\subsection*{\texorpdfstring{\(K\)}{K}-optimal chains}

In Corollary~\ref{cor:partition-chain}, a single merge from three bins
to two determines whether a full optimal chain exists. Does a single
merge still suffice for an arbitrary starting capacity?

We now extend the criterion in Proposition~\ref{prop:join-minima} to
an arbitrary starting capacity. Fix an integer \(K\ge0\). We claim
that \(H\) is optimal from \(K\) if and only if
\begin{equation}
             M_k\le\max\{K,\beta_k\}\qquad(1\le k<n).
 \label{eq:join-start}
\end{equation}
Indeed, suppose \(H\) is optimal from \(K\). At \(C=\max\{K,\beta_k\}\),
we have \(|H_C|=B_C\le k\), so \(M_k\le C\) by \eqref{eq:tree-threshold}.
Conversely, suppose \eqref{eq:join-start} holds and let \(C\ge K\).
If \(B_C=k<n\), then \(M_k\le\max\{K,\beta_k\}\le C\), so
\(|H_C|\le k=B_C\) by \eqref{eq:tree-threshold}.
The case \(B_C=n\) is immediate.

We call a sequence \(P_n,\ldots,P_1\) a \emph{\(K\)-optimal chain}
if each \(P_k\) is a \(k\)-bin packing at capacity \(\max\{K,\beta_k\}\)
and each \(P_{k-1}\) is obtained by merging two bins of \(P_k\).
For \(K=L\), this recovers the definition of a full optimal chain.
In general, however, a \(k\)-bin packing at capacity \(\max\{K,\beta_k\}\)
need not have maximum load \(\max\{K,\beta_k\}\). Indeed,
\(\load(P_n)=L\), whereas \(\max\{K,\beta_n\}=K\).

\begin{corollary}\label{cor:adjacent}
The following are equivalent.
\begin{conditions}
\item\label{part:adjacent-start} \(K\) is a starting capacity for \(I\).
\item\label{part:adjacent-chain} A \(K\)-optimal chain exists.
\item\label{part:adjacent-tests} Either \(I_{\mathrm{res}}\) is a
singleton or, setting \(k=|I\setminus I_{\mathrm{res}}|+2\), some
\((k+1)\)-bin packing at capacity \(\max\{K,\beta_{k+1}\}\) can be
merged into a \(k\)-bin packing at capacity \(\max\{K,\beta_k\}\).
\end{conditions}
\end{corollary}

\begin{proof}
Put \(c_k=\max\{K,\beta_k\}\) for \(1\le k<n\).
Let \(H\) be optimal from \(K\). Perform its merges in nondecreasing
order of join weight, writing \(P_k\) for the partition with \(k\) bins.
For \(k<n\), the last merge has weight \(M_k\) and no earlier merge is
heavier. Thus every nonsingleton bin of \(P_k\) weighs at most \(M_k\le c_k\) by
\eqref{eq:join-start}. This gives a \(K\)-optimal chain, proving
(\ref{part:adjacent-start}) \(\Rightarrow\)
(\ref{part:adjacent-chain}). The implication (\ref{part:adjacent-chain})
\(\Rightarrow\) (\ref{part:adjacent-tests}) is immediate.

For (\ref{part:adjacent-tests}) \(\Rightarrow\) (\ref{part:adjacent-start}),
suppose \(K\) is not a starting capacity for \(I\).
Then \(|I_{\mathrm{res}}|\ge4\) by
Theorem~\ref{thm:cutoff}(\ref{part:cutoff-zero}) and the deletion rule.
Let \(a\le D\) be as in Theorem~\ref{thm:cutoff}(\ref{part:cutoff-positive}),
so \(K<a\).
On \(I_{\mathrm{res}}\), the optimal bin count is three at \(a-1\)
by Theorem~\ref{thm:cutoff}(\ref{part:cutoff-positive})
and two at \(D=\beta_2^{\mathrm{o}}(I_{\mathrm{res}})\) by definition.
On \(I\), every deleted item weighs more than \(D\) by
Theorem~\ref{thm:cutoff}(\ref{part:cutoff-positive}) and therefore
stands alone at both capacities. Thus, setting
\(k=|I\setminus I_{\mathrm{res}}|+2\), we obtain
\[
 B_{a-1}=k+1,\qquad B_D=k.
\]
Suppose \(P_{k+1}\) merges into \(P_k\) as in (\ref{part:adjacent-tests}).
Since \(c_{k+1}\le a-1\) and \(B_{a-1}=k+1\), \(P_{k+1}\) is optimal
at \(a-1\). Similarly, since \(c_k\le D\) and \(B_D=k\), \(P_k\) is
optimal at \(D\). Since \(P_k\) coarsens \(P_{k+1}\),
Lemma~\ref{lem:nested} gives compatibility at \(a-1\) and \(D\),
contradicting Theorem~\ref{thm:cutoff}.
\end{proof}

We now give the analogue of Corollary~\ref{cor:prescribed} for
\(K\)-optimal chains.

\begin{corollary}\label{cor:prescribed-start}
Suppose \(|I_{\mathrm{res}}|\ge4\) and put
\(k=|I\setminus I_{\mathrm{res}}|+2\).
A merge \(P_{k+1}\to P_k\) as in
Corollary~\ref{cor:adjacent}(\ref{part:adjacent-tests}) extends to a
\(K\)-optimal chain if and only if at most one nonsingleton bin
of \(P_{k+1}\) weighs more than \(\max\{K,\beta_{k+2}\}\).
\end{corollary}

\begin{proof}
Put \(c_j=\max\{K,\beta_j\}\) for \(1\le j\le n\).
If two nonsingleton bins of \(P_{k+1}\) weigh more than \(c_{k+2}\),
no single split gives a \((k+2)\)-bin packing at \(c_{k+2}\).

For the converse, we extend the prescribed merge \(P_{k+1}\to P_k\)
in both directions. Note that the condition that at most one
nonsingleton bin of \(P_{k+1}\) weighs more than \(c_{k+2}\) will
be needed only in the final step of the proof, when we split
\(P_{k+1}\) to obtain \(P_{k+2}\).

We first construct \(P_{k-1},\ldots,P_1\) by successive merges.
Given \(P_j\), where \(2\le j\le k\), it suffices to find two bins
of combined load at most \(c_{j-1}\). Let \(J\) be the set of items
remaining after the first \(j-2\) deletions. Since the deleted items
occupy at most \(j-2\) bins of \(P_j\), at least two bins lie entirely
in \(J\). We claim that \(w(J)\le c_{j-1}\), so any two such bins
can be merged. Otherwise, for every \(r\in I\setminus J\), the
deletion rule gives \(w_r+s\ge w(J)>c_{j-1}\). Thus, at capacity
\(c_{j-1}\), the \(j-2\) deleted items must stand alone and \(J\)
requires at least two bins, contradicting \(B_{c_{j-1}}\le j-1\).

It remains to split \(P_{k+1}\) down to the singleton partition
\(P_n\). If \(c_{k+1}=K\) or \(k+2=n\), any sequence of splits suffices.

Suppose now that \(c_{k+1}>K\) and \(k+2<n\). We first show that
the weights on \(I_{\mathrm{res}}\) belong to \(\exc\).
By Corollary~\ref{cor:adjacent}, the prescribed merge implies that
\(K\) is a starting capacity for \(I\). If the least starting capacity
\(a\) were positive, then \(\beta_3^{\mathrm{o}}(I_{\mathrm{res}})<a\le K\)
by Theorem~\ref{thm:cutoff}(\ref{part:cutoff-positive}). Adding the
\(k-2\) deleted items as singletons to an optimal three-bin partition
of \(I_{\mathrm{res}}\) would give a \((k+1)\)-bin packing at \(K\),
contradicting \(c_{k+1}>K\). Thus \(a=0\), so the weights on
\(I_{\mathrm{res}}\) belong to \(\exc\) by
Theorem~\ref{thm:cutoff}(\ref{part:cutoff-zero}).

Since \(|I_{\mathrm{res}}|=n-k+2>4\), only the last five rows of
Table~\ref{tab:exception} apply. In each case, pairing off the lightest
items until four bins remain gives loads at most \(w_1+w_2\). Adding
back the \(k-2\) deleted items as singletons gives
\[
 \beta_{k+2}\le w_1+w_2=\beta_{n-1}.
\]
Hence \(c_{k+2}=\cdots=c_{n-1}\), so it suffices to find the first
split, after which all subsequent splits may be arbitrary.

Choose a heaviest nonsingleton bin \(A\) of \(P_{k+1}\). By hypothesis,
every other nonsingleton bin weighs at most \(c_{k+2}\). Since every
item in \(I_{\mathrm{res}}\) weighs at most \(w_1+w_2\le c_{k+2}\),
at most \(k-2\) singletons can weigh more than \(c_{k+2}\). Thus,
among the \(k\) remaining bins, we may choose a bin \(B\) with
\(w(B)\le c_{k+2}\).

We claim that any split \(A=X\sqcup Y\)
into nonempty parts gives a \((k+2)\)-bin packing at \(c_{k+2}\).
Otherwise, we may assume \(w(X)>c_{k+2}\). Since
\(w(B)\le c_{k+2}<w(X)\), we have \(w(B\cup Y)<w(A)\).
Thus, moving \(Y\) from \(A\) to \(B\) gives a
\((k+1)\)-bin partition in which every nonsingleton bin weighs
strictly less than \(w(A)\le c_{k+1}=\beta_{k+1}\), contradicting
the definition of \(\beta_{k+1}\).
\end{proof}

\section{Minimum-cost merge trees}\label{sec:huffman}

We can express the cost of a merge tree \(H\) in terms of its join
weights or its cut sizes.
Writing \(d_i\) for the depth of leaf \(i\), we have
\begin{equation}
 \sum_{i=1}^n w_i d_i
   =\sum_{k=1}^{n-1}M_k
   =\sum_{C=0}^{W-1}\bigl(|H_C|-1\bigr).
 \label{eq:cost}
\end{equation}
The first equality follows since \(w_i\) occurs in exactly \(d_i\)
join weights, one for each ancestor of leaf \(i\).

For the second equality, recall from \eqref{eq:tree-threshold} that
\(|H_C|-1\) counts the joins heavier than \(C\). A join of weight
\(M_k\) therefore contributes \(1\) to \(|H_C|-1\) precisely at
\(C=0,\ldots,M_k-1\), giving a total contribution of \(M_k\).

Huffman's algorithm starts with the singleton partition
and repeatedly merges the two lightest bins, breaking ties arbitrarily,
until only one bin remains.
We call any resulting tree a \emph{Huffman tree}. The multiset of
bin loads after each merge is independent of how ties are broken.
Every Huffman tree has minimum cost~\cite[pp.~1099--1100]{huffman}.

\begin{corollary}\label{cor:mincost}
The weights are admissible if and only if the minimum cost of a merge
tree is \(\sum_{k=1}^{n-1}\beta_k\). In that case the minimum-cost
trees are precisely the universally optimal trees.
\end{corollary}

\begin{proof}
By \eqref{eq:cost}, the cost of any merge tree \(H\) is
\[
  \sum_{k=1}^{n-1}M_k\geq\sum_{k=1}^{n-1}\beta_k,
\]
since \(M_k\geq\beta_k\) for every \(k\). Equality holds if and only if
\(M_k=\beta_k\) for every \(k\), which by Proposition~\ref{prop:join-minima}
is equivalent to \(H\) being universally optimal. Thus the minimum cost
is \(\sum_k\beta_k\) if and only if a universally optimal tree exists,
that is, if and only if the weights are admissible. In that case the
minimum-cost trees are precisely the universally optimal trees.
\end{proof}

Corollary~\ref{cor:mincost} shows that if some merge tree is optimal
from \(0\), then every minimum-cost tree is optimal from \(0\).
To replace \(0\) by an arbitrary capacity \(K\), we need a stronger
hypothesis.

\begin{lemma}\label{lem:huffman-start}
If a Huffman tree is optimal from \(K\), then every minimum-cost tree
is optimal from \(K\).
\end{lemma}

\begin{proof}
Let \(G\) be a Huffman tree optimal from \(K\) and let \(H\) be a
minimum-cost tree. We first restrict the last sum in \eqref{eq:cost}
to capacities below \(K\) and show that its value for \(G\) is at most
that for \(H\).

Indeed,
\[
 \sum_{C=0}^{K-1}\bigl(|H_C|-1\bigr)
   =\sum_{k=1}^{n-1}\min\{M_k(H),K\}.
\]
The same identity holds for \(G\). Glassey and
Karp~\cite[Theorem~1]{glassey} showed that every Huffman tree
minimizes \(\sum_{k=1}^{n-1}f(M_k)\) for every nondecreasing
concave function \(f\colon[0,\infty)\to\mathbb R\). Taking
\(f(x)=\min\{x,K\}\), we see that \(G\) minimizes the sum on the right.

Since \(G\) and \(H\) have the same cost, the preceding comparison
and \eqref{eq:cost} give
\[
 \sum_{C=K}^{W-1}(B_C-1)
 =\sum_{C=K}^{W-1}(|G_C|-1)
 \geq\sum_{C=K}^{W-1}(|H_C|-1)
 \geq\sum_{C=K}^{W-1}(B_C-1).
\]
Thus equality holds throughout. Since \(|H_C|\geq B_C\) term by term,
it follows that \(H\) is optimal from \(K\).
\end{proof}

Thus, among all minimum-cost trees, every Huffman tree attains the
largest least starting capacity.

In Lemma~\ref{lem:huffman-start}, we cannot replace ``a Huffman tree''
by ``a minimum-cost tree.'' For \((1,1,2,2)\), the two pairings in
Example~\ref{ex:obstruction} give the join vectors \((2,4,6)\) and
\((3,3,6)\). Huffman's algorithm produces the first tree. Both trees
have cost \(12\), so both have minimum cost.
By Lemma~\ref{lem:balanced}, the second tree is optimal
from \(3\), whereas the first has least starting capacity \(4\).

Suppose \(n\geq2\) and \(L+s\geq U\). Every proper subset of
\(I'\) weighs at most \(U-s\leq L\), so Huffman's algorithm can
always leave item \(n\) until the last merge.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:ordinary}]
It remains to prove that (\ref{part:ordinary-tree}) implies
(\ref{part:ordinary-cost}). Suppose the weights are ordinarily admissible.
If they are admissible, the result follows from Corollary~\ref{cor:mincost}.
Otherwise, they lie outside \(\exc\), so \(L+s\ge U\) by
(\ref{part:ordinary-test}). Choose a Huffman
tree \(G\) with root children \(\{n\}\) and \(I'\). For \(L\le C<U\),
item \(n\) must stand alone and \(I'\) must split. Both children of
\(I'\) weigh at most \(U-s\le L\), so \(|G_C|=B_C=3\).
For \(\max\{L,U\}\leq C<W\), both root children fit, so \(|G_C|=B_C=2\).
For \(C\geq W\), we have \(G_C=\{I\}\). The result follows from
Lemma~\ref{lem:huffman-start}.
\end{proof}

We can construct a Huffman tree on \(I\) by running Huffman's algorithm on
\(I_{\mathrm{res}}\) and restoring the deleted items in reverse order.
Indeed, whenever \(n\geq2\) and \(L+s\geq U\), attaching item \(n\)
at a new root turns any Huffman tree on \(I'\) into a Huffman tree
on \(I\). By Lemma~\ref{lem:delete}, each restoration preserves the
least starting capacity.

For a Huffman tree with at least three leaves, the weight of the
penultimate merge is a starting capacity. To see this, let \(b\) be
the largest load when three bins remain and \(h\) the sum of the other
two. The penultimate merge has weight \(h\leq2b\). Since Huffman's
merge weights are nondecreasing, every join except the root weighs
at most \(h\). At every capacity \(C\geq h\), the tree therefore uses
two bins if \(C<W\) and one otherwise, which is optimal.

\begin{theorem}\label{thm:relative}
Let \(a>0\) be the least starting capacity for \(I\).
Every minimum-cost tree is optimal from \(2a-2\). Moreover, if a
minimum-cost tree has least starting capacity \(2a-2\), another
has least starting capacity \(a\).
\end{theorem}

\begin{proof}
Put \(t=a-1\) and \(D=\beta_2^{\mathrm{o}}(I_{\mathrm{res}})\).
By Theorem~\ref{thm:cutoff}(\ref{part:cutoff-positive}),
\(w(I_{\mathrm{res}})=a+D\le3t\). Since the ordinary test fails on
\(I_{\mathrm{res}}\), we have \(|I_{\mathrm{res}}|\geq4\). Run Huffman's
algorithm on \(I_{\mathrm{res}}\). When three bins remain, their
loads sum to \(h+b=w(I_{\mathrm{res}})\). Since \(h\leq2b\), we have
\[
 h\le\tfrac23(h+b)=\tfrac23w(I_{\mathrm{res}})\le2t=2a-2.
\]
Restoring the deleted items gives a Huffman tree on \(I\) optimal
from \(h\). By Lemma~\ref{lem:huffman-start}, every minimum-cost
tree is therefore optimal from \(h\), hence from \(2a-2\).

Now suppose a minimum-cost tree has least starting capacity \(2a-2\).
Since this tree is optimal from \(h\), we must have \(h\geq2a-2\).
Thus equality holds throughout the display, giving \(h=2t\) and
\(b=t\). The other two bins each weigh at most \(t\) and together
weigh \(2t\), so all three bins have load \(t\).

We now modify the Huffman tree constructed above to obtain another
minimum-cost tree with least starting capacity \(a\). By
Lemma~\ref{lem:delete}, it suffices to verify optimality from \(a\)
on \(I_{\mathrm{res}}\). Since \(I_{\mathrm{res}}\) contains at least four
items, one of the three bins is nonsingleton. Let its
children have weights \(u,v\) and pair one child with each of the
other two bins. This replaces joins of weights \(t,2t\) by joins of
weights \(t+u,t+v\). Since \(u+v=t\), the sum of the join weights
is unchanged, so the tree still has minimum cost by~\eqref{eq:cost}.

As \(a+D=3t\), we have \(D=2t-1\). Since \(u,v\geq1\) and \(u+v=t\),
both new loads are at most \(D\). Thus the root children of the
rearranged subtree form an optimal two-bin partition of
\(I_{\mathrm{res}}\) with smaller load \(a\).
By Lemma~\ref{lem:balanced}, the rearranged subtree is optimal from
\(a\), as required.
\end{proof}

For \((1,1,2,2)\), we have \(I_{\mathrm{res}}=I\) and the weights
lie outside \(\exc\). Since an optimal two-bin partition has loads
\((3,3)\), Theorem~\ref{thm:cutoff} gives \(a=3\). Thus the two
minimum-cost trees considered after Lemma~\ref{lem:huffman-start}
attain the worst and best possible least starting capacities among
minimum-cost trees, \(2a-2=4\) and \(a=3\), respectively.

\section{Further directions}\label{sec:capacity-sets}

Call a set of capacities \(\mathcal C\) \emph{compatible} if there
exists a single merge tree optimal at every \(C\in\mathcal C\).
An \emph{interval of capacities} is a set of the form
\(\{K,K+1,\ldots,T\}\) or \(\{K,K+1,\ldots\}\). We call the former
a \emph{finite interval} and the latter an \emph{infinite interval}.

For any multiset of weights, Theorem~\ref{thm:pair} implies that
if an infinite interval is incompatible, then it contains an
incompatible pair. Does the same hold for an arbitrary set of
capacities? The answer is no. In fact, no fixed number of capacities
suffices to witness incompatibility in general.

\begin{proposition}\label{prop:prescribed-capacities}
For every integer \(r\ge2\), there exist a multiset of weights and
a set \(\mathcal C\) of \(r\) ordinary capacities such that
\(\mathcal C\) is incompatible but every proper subset of
\(\mathcal C\) is compatible.
\end{proposition}

\begin{proof}
We seek \(2r\) items and ordinary capacities \(C_1<\cdots<C_r\) such
that every optimal packing at \(C_i\) consists of \(i\) pairs and
\(2r-2i\) singletons. If a merge tree \(H\) were optimal at all these
capacities, the \(i\) pairs in \(H_{C_i}\) would also belong to
\(H_{C_r}\). Thus the \(i\)th smallest load in \(H_{C_r}\) would be
at most \(C_i\), giving
\[
    W\le\sum_{i=1}^r C_i.
\]

To establish incompatibility of the full set, we shall exceed this
bound by one unit.
Let \(x_0<\cdots<x_r\) be positive integers to be chosen later.
Take \(2r\) items arranged in \(r\) pairs, with the \(i\)th pair
consisting of items of weights \(x_{i-1}\) and \(x_i+1\). Set \(C_i\)
equal to the load of this pair. Thus
\[
    C_i=x_{i-1}+x_i+1\qquad(1\le i\le r).
\]
Now increase the weight of the first item from \(x_0\) to \(x_0+1\),
leaving the capacities unchanged. Hence \(W=1+\sum_{i=1}^r C_i\).

For any choice of \(x_0<\cdots<x_r\) and any \(1\le j\le r\), we
shall construct packings at the capacities \(C_i\) with \(i\ne j\),
each coarsening the preceding one. We shall then choose the \(x_i\)
to ensure optimality.

For \(j=1\), retain the original pairing. For \(j>1\), exchange the
items of weights \(x_i+1\) and \(x_i\) in pairs \(i\) and \(i+1\)
successively for \(i=1,\ldots,j-1\). Each exchange transfers one unit
of load from the former pair to the latter. In either case, the
resulting pair loads are
\[
    C_1,\ldots,C_{j-1},C_j+1,C_{j+1},\ldots,C_r.
\]
Since the capacities are strictly increasing integers, the first
\(i\) pairs fit at \(C_i\) whenever \(i\ne j\).

It remains to show that at each \(C_i\), no three items fit together
and at most \(i\) disjoint pairs fit. Put \(N=2^{r+1}\) and
\(x_i=N+2^i\). Since every item weighs more than \(N\) and
\(L\le C_1<\cdots<C_r<3N\), all the prescribed capacities are ordinary
and no three items fit together at any of them. Moreover, for \(i<r\),
\[
    C_i=2N+3\cdot2^{i-1}+1\le N+x_{i+1}.
\]
Hence no item of weight at least \(x_{i+1}\) can be paired at \(C_i\).
This leaves only \(2i+1\) items, so at most \(i\) pairs fit. The same
bound is immediate for \(i=r\).

Thus the constructed packings are optimal. By Lemma~\ref{lem:nested},
\(\mathcal C\setminus\{C_j\}\) is compatible for every \(j\), so every
proper subset of \(\mathcal C\) is compatible. Since every optimal
packing at \(C_i\) consists of \(i\) pairs and \(2r-2i\) singletons,
our opening argument establishes incompatibility of the full set.
\end{proof}

The construction in Proposition~\ref{prop:prescribed-capacities}
uses \(r\) singleton intervals separated by \(r-1\) gaps.
What happens if we bound the number of intervals?
For \(g\ge1\), let \(h(g)\) be the least integer \(h\) such that,
for every multiset of weights, every incompatible union of at most
\(g\) finite intervals contains an incompatible subset of size at
most \(h\). If no such integer exists, put \(h(g)=\infty\).
By definition, \(h(1)\le h(2)\le h(3)\le\cdots\),
and Proposition~\ref{prop:prescribed-capacities} gives \(h(g)\ge g\)
for \(g\ge2\).

Even for a single finite interval, two capacities need not suffice.

\begin{lemma}\label{lem:single-interval}
\(h(1)\ge3\).
\end{lemma}

\begin{proof}
Consider thirteen unit items and the interval \(\{3,4,5\}\). We have
\((B_3,B_4,B_5)=(5,4,3)\). The loads \((2,2,3,3,3)\) at \(3\) can
be merged into \((4,3,3,3)\) at \(4\) or \((5,5,3)\) at \(5\).
Likewise, \((2,3,4,4)\) at \(4\) gives \((5,4,4)\) at \(5\).
Applying Lemma~\ref{lem:nested} separately to each pair, we conclude
that every pair of capacities in the interval is compatible.

The two merges involving capacity \(4\) use different packings at
\(4\). We show that this is unavoidable. A tree optimal at all three
capacities must leave three bins
unchanged from \(3\) to \(4\). These bins each weigh at most \(3\) and
the new bin weighs at most \(4\). Since \(13=3+3+3+4\), the loads at
\(4\) must be \((4,3,3,3)\). No two of these bins fit together at
\(5\), contradicting \(B_5=3\). Thus the interval is incompatible.
\end{proof}

We leave the determination of \(h(g)\) and its analogue when one
additional infinite interval is allowed to future work.

\paragraph{Disclosure of AI Use.}
The author made extensive use of OpenAI's Codex and ChatGPT to
explore research questions, formulate conjectures, develop proofs
and constructions, conduct exploratory computations and search the
literature.

These tools also drafted substantial portions of the manuscript and
assisted in reviewing the mathematical arguments and exposition.
The author selected and refined the arguments, determined the
organization of the manuscript and revised the exposition.
The author independently verified the mathematical arguments and
references and assumes full responsibility for the contents of this work.

\filbreak

\end{document}